\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Two certificates for trifferent codes},pdfauthor={Sarvesh Kapre}}
\begin{document}
\begin{center}
{\Large\bfseries Two certificates for trifferent codes\par}
\medskip Sarvesh Kapre \quad December 12, 2026
\end{center}

A ternary code is \emph{trifferent} if any three distinct words take all three letters at some common coordinate. We give reproducible certificates for a family with two occurrences of the letter 2 per word and for a separate unrestricted example. Neither bound is asserted to be optimal or the first of its size.

\paragraph{An ordered construction.} We formalize the theta construction proposed in \href{https://repository.tudelft.nl/record/uuid:57a405cf-c3f2-4aa2-afd0-7c2840a9c8b6}{N.~N.~Amarnani, \emph{Bounds on Trifferent Codes}, Section 6.1}. For $t\ge1$ choose one row $(H,L,I,R)$ and one position $0\le p<t$. Concatenate
\[
                 H\,L^p\,I\,R^{t-1-p}
\]
where powers denote repetition. The ten rows are as follows.
\begin{center}\small\ttfamily
\begin{tabular}{cccc|cccc}
H & L & I & R & H & L & I & R\\\hline
20 & 0000 & 2111 & 1001 & 11 & 0010 & 0220 & 0000\\
21 & 1010 & 2010 & 0010 & 00 & 0110 & 0022 & 1111\\
00 & 0010 & 2211 & 1011 & 11 & 0000 & 0122 & 1001\\
11 & 0100 & 2201 & 1101 & 12 & 0110 & 0002 & 1111\\
11 & 1101 & 1221 & 1011 & 02 & 1011 & 1012 & 1010\\
\end{tabular}\end{center}
Each header and its central block together contain exactly two 2s. The side blocks are binary. To check separation, keep the headers and only those blocks that are central for at least one of the three selected words. Deleting all other blocks preserves the left, central and right comparisons among their positions. The resulting indices are still distinct and belong to the construction for $t'=1,2$ or $3$. For each of these sizes, enumerate the ten rows at every position and check every unordered triple of indices. The respective checks cover $120$, $1140$ and $4060$ triples and all succeed. The separating coordinate lifts back to the original words. This also implies injectivity since there are at least three indices.

Thus $10t$ words of length $4t+2$ suffice. Appending zeros preserves separation and the number of 2s, giving $10\lfloor(n-2)/4\rfloor$ words at each length $n\ge6$.

\paragraph{An unrestricted example.} At length ten the following 30 distinct words give a lower bound of 30 when the number of 2s is unrestricted.
\begin{center}\small\ttfamily
\begin{tabular}{ccccc}
0000000000 & 1012012221 & 2021021111 & 0111000120 & 1120012011\\
2102021200 & 0222000210 & 1201012101 & 2210021020 & 0000111111\\
1012120001 & 2021102221 & 0111111200 & 1120120121 & 2102102011\\
0222111020 & 1201120211 & 2210102101 & 0000222221 & 1012201111\\
2021210001 & 0111222011 & 1120201200 & 2102210120 & 0222222101\\
1201201021 & 2210210211 & 0000000112 & 0120002202 & 1120121202\\
\end{tabular}\end{center}
For each of the $\binom{30}3=4060$ triples, scan the ten columns until three different letters appear. Every triple passes. The Lean files \texttt{ThetaFamily\_Verified.lean} and \texttt{Code30.lean} verify the two arguments separately. For related finite classifications see \href{https://doi.org/10.1016/j.exco.2024.100139}{Kurz, \emph{Examples and Counterexamples} (2024)}.

\par\medskip\noindent{\small\textbf{Proof files and authorship.}
\href{https://github.com/sarveshkapre/discoveries/tree/455bd8e7ad35d92e4be0a9a040e54573e6d30ee2/solves/trifferent-codes}{Lean source at the proof revision}. Sarvesh Kapre directed the research and reviewed the full mathematical argument. OpenAI Codex developed the arguments, wrote the Lean proofs and drafted the manuscript. The text is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\end{document}